\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=blue!45!black,
  urlcolor=blue!45!black,
  pdftitle={Sharp Finite-Copy Stability for Fixed-Order Compatibility of Quantum Process Matrices},
  pdfauthor={Lin Tao}
}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\Id}{\mathbf{1}}

\newcommand{\Cfix}{\mathcal{C}_{\mathrm{fix}}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\HS}[1]{\left\lVert #1\right\rVert_2}
\newcommand{\trnorm}[1]{\left\lVert #1\right\rVert_1}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\title{\bfseries Sharp Finite-Copy Stability for Fixed-Order Compatibility of Quantum Process Matrices}
\author{
  Lin Tao\\
  \normalsize Independent Researcher, Shanghai, China\\
  \normalsize \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
  \normalsize ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}
}
\date{14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Which failures of normalization can repeated trials reveal when laboratories have limited control over the order of access? For a quantum process matrix on n ports, independent repetition fixes the tensor power. With arbitrary joint control at each port, the first failure occurs at the size of a smallest blocking family of supported terms, at most n whenever no fixed order is compatible. We also allow prescribed orders of visits with local memory. If allowed schedules survive common deletion and relabeling of copies, testing through n copies suffices. The trace-norm distance to normalized processes passing all allowed tests is bounded by a dimension-dependent constant times the largest defect through n copies raised to the power 1/n. Full-rank classical cycles show that this exponent is sharp even for restricted schedules. A three-port example separates restricted testing from both synchronized and unrestricted control. For single-copy product instruments, we derive an exact distance to the union of fixed orders for a class of two-party qubit processes and characterize when deleting a term is optimal.\end{abstract}


\section{Introduction}

The process-matrix framework assigns probabilities to local quantum instruments without imposing a global causal order among the operation ports. A process matrix may therefore be compatible with no single fixed order, or may be a convex mixture of different fixed orders. A difficulty appears when one asks how such processes compose. Jia and Sakharwade established a necessary-and-sufficient Hilbert--Schmidt support criterion for the validity of the product of two multipartite processes, and exhibited classical and quantum examples whose tensor product is not a valid process \cite{JiaSakharwade2018}. The two-copy obstruction is consequently established prior work.

The present question is narrower than a general composition problem. We fix the tensor product by an explicit independent-repetition premise and ask what follows if the same port is additionally allowed to jointly control the input and output systems belonging to all copies. These two assumptions must not be conflated. Independent factorization determines the product operator in the declared finite-dimensional complex process model. The ability to implement arbitrary joint deterministic operations on the grouped same-port systems is a further operational resource. If the copies remain separately accessible and only separate single-copy operations are allowed, the product probabilities factorize and the restriction studied here does not follow.

Our main results are a finite-copy characterization and a quantitative stability theorem. First, every obstruction to validity of a grouped tensor power is represented by a finite family of supported terms whose input-only ports are covered by output-active ports. Any such family can be reduced to at most \(n\) terms. Absence of a blocking family is equivalent to the existence of one fixed-compatible total order. Second, a small \(n\)-copy normalization defect forces the normalized process matrix to be close in trace norm to the union of fixed-order process matrices. A classical directed cycle shows that the Hölder exponent \(1/n\) cannot be improved uniformly at fixed qubit dimensions.

Sections~\ref{sec:access} and~\ref{sec:repair} examine how the answer changes with the tests. With prescribed sequences of visits the appropriate target is the set passing those sequences. A single-copy comparison instead asks how much a local outcome distribution must change to restore a fixed order. The distinction affects both detectability and the optimal repair.

The paper is entirely within the finite-dimensional complex process-matrix framework. The compatible order is a property of the declared operational port constraints; it is not identified with microscopic precedence in spacetime. In particular, the theorem is not a no-go result against every quantum-switch implementation or every model of indefinite causal structure. Such an inference would require establishing that the matched-port joint controls assumed below are physically available in the implementation under consideration.

\section{Process matrices, repetitions, and the defect}

\subsection{Single-trial process matrices}

Let \(V=\{1,\ldots,n\}\) be a set of declared operation ports. Port \(i\) has finite-dimensional input and output spaces \(I_i\) and \(O_i\), with dimensions \(d_{I_i}\) and \(d_{O_i}\). Write
\[
d_I=\prod_{i=1}^n d_{I_i},\qquad
d_O=\prod_{i=1}^n d_{O_i},\qquad
D=d_Id_O.
\]
All tensor products in this paper refer to operational input and output interfaces, not to physical locations.

We use a Choi convention in which a deterministic local operation is represented by a positive Choi operator \(M_i\) satisfying
\[
M_i\geq0,\qquad \Tr_{O_i}M_i=\Id_{I_i}.
\]
An instrument consists of positive Choi operators whose sum is deterministic. A process matrix \(W\) gives probabilities by
\[
p(a_V\mid x_V)
=
\Tr\!\left[
W\bigotimes_{i=1}^n M_{i,a_i\mid x_i}
\right].
\]
Validity requires
\begin{equation}
W\geq0,\qquad
\Tr\!\left[W\bigotimes_{i=1}^n M_i\right]=1
\quad\text{for all local CPTP }M_i.
\label{eq:process-validity}
\end{equation}
Choosing the completely depolarizing operation at every port gives
\[
\Tr W=d_O.
\]
We use the normalized operator
\[
\rho:=\frac{W}{d_O},
\]
which is a density operator on the total wire Hilbert space. This normalization is mathematical; it does not make \(\rho\) a freely preparable state on which arbitrary global measurements are available.

\subsection{Independent repetition and matched-port control}

We separate two assumptions.

\begin{definition}[Independent repetition (IR)]
For \(k\) trials, probabilities for all independently chosen single-trial instruments factor as products of their single-trial probabilities. If the \(k\)-trial description is a multilinear quantum process on the declared wire spaces, informational completeness of product instrument elements fixes its operator uniquely as \(W^{\otimes k}\), up to wire permutation.
\end{definition}

The uniqueness statement uses the full complex matrix model and the complete local instrument spaces as declared input. Positive Choi operators scaled to be trace-nonincreasing span the Hermitian operator space, and each can be completed to an instrument by a completely positive residual. Thus agreement on the full product record determines the multilinear functional. This need not hold if the composition rule or the underlying state space is changed.

\begin{definition}[Matched-port joint control (JC)]
For \(k\) trials, the \(k\) occurrences of each port \(i\) are grouped into input \(I_i^{\otimes k}\) and output \(O_i^{\otimes k}\). At each grouped port, arbitrary joint CPTP maps from \(I_i^{\otimes k}\) to \(O_i^{\otimes k}\) are permitted. Different port groups choose their settings independently.
\end{definition}

JC is an additional capability, not a consequence of IR. In particular, a sequential or time-delocalized physical realization need not permit one agent to hold and jointly control all same-port occurrences across trials. If only separate single-copy instruments are available, the tensor product remains normalized by factorization and the conclusions below do not follow.

We say that \(W\) is \(k\)-stable if \(W^{\otimes k}\), regrouped by JC, satisfies the normalization condition in \cref{eq:process-validity} for every grouped-port CPTP choice. Define the normalization defect
\begin{equation}
\Delta_k(W):=
\sup_{\{M_i\ {\rm joint\ CPTP}\}}
\left|
\Tr\!\left[
W^{\otimes k}\bigotimes_{i=1}^n M_i
\right]-1
\right|.
\label{eq:defect}
\end{equation}
The product \(W^{\otimes k}\) is positive, so only normalization can fail. The defect is a hypothetical discrepancy predicted by IR+JC; it is not a claim that a valid physical device produces a probability different from one. By using depolarizing operations on extra copies,
\begin{equation}
\Delta_k(W)\leq\Delta_\ell(W)\qquad(k\leq\ell).
\label{eq:monotone}
\end{equation}

\subsection{Fixed-compatible orders}

For \(S\subseteq V\), hold the instruments inside \(S\) fixed and sum over outcomes outside \(S\). The cut \(S\) is safe if the resulting marginal is independent of the choices of deterministic instruments outside \(S\). A partial order is compatible if all its downsets are safe. A total order is compatible if all its prefixes are safe. If a partial order is compatible, every linear extension is compatible because its prefixes are downsets. Existence of a compatible order does not imply uniqueness or identify a microscopic temporal order.

\section{Support criteria and finite-copy characterization}

Choose on every input and output wire a Hermitian Hilbert--Schmidt orthogonal basis consisting of the identity and traceless elements. Normalize each traceless basis element to Hilbert--Schmidt norm one; its operator norm is then at most one. The identity has operator norm one and Hilbert--Schmidt norm equal to the square root of the wire dimension. Tensor products of these elements form an orthogonal product basis \(\{B_t\}\) on the full wire space. Define the real moments
\[
q_t:=\Tr(\rho B_t),\qquad |q_t|\leq1,\qquad q_0=1,
\]
where \(t=0\) denotes the identity string. Orthogonality implies that a nonidentity term is supported precisely when its moment is nonzero.

For each supported nonidentity term \(t\), define
\[
P(t):=\{i:\text{the input factor at }i\text{ is nonidentity and the output factor is identity}\},
\]
and
\[
Q(t):=\{i:\text{the output factor at }i\text{ is nonidentity}\}.
\]
The sets are disjoint. The active ports of \(t\) are \(P(t)\cup Q(t)\).

\begin{lemma}[Process normalization support rule]
A positive operator \(W\) with \(\Tr W=d_O\) is a valid process matrix if and only if every supported nonidentity term \(t\) has \(P(t)\neq\varnothing\).
\end{lemma}

\begin{proof}
If a term has an input-only factor at some port, its contraction with every deterministic Choi operator at that port vanishes, because the output trace of a CPTP Choi operator is the identity on the input. Thus every nonidentity term satisfying the rule vanishes in a deterministic contraction, and the identity term gives normalization.

Conversely, suppose a supported nonidentity term has no input-only factor. At every active port its output factor is nonidentity and traceless. Write its local factor as \(L_i=A_i\otimes C_i\), with \(\|A_i\|_\infty,\|C_i\|_\infty\leq1\) and \(\Tr C_i=0\). The two operators
\[
M_i(s_i)=\frac{\Id+s_iL_i}{d_{O_i}},\qquad s_i\in\{-1,+1\},
\]
are positive CPTP Choi operators. Use depolarizing operations at inactive ports. The signed average of the resulting deterministic contractions isolates the nonzero coefficient of the chosen term. If every contraction were one, that average would vanish, a contradiction. This is the standard Hilbert--Schmidt process support rule \cite{OreshkovGiarmatzi2016,JiaSakharwade2018}.
\end{proof}

\begin{lemma}[Safe-cut criterion]
A cut \(S\) is safe if and only if every supported term active outside \(S\) has at least one input-only port outside \(S\). Consequently, a total order is compatible if and only if the last active port of every supported nonidentity term is input-only.
\end{lemma}

\begin{proof}
An input-only factor outside \(S\) vanishes when the corresponding external outcome is summed, proving sufficiency. If a supported term violates the condition, all its active outside factors are output-active. Signed differences of the two CPTP operators used in the preceding lemma isolate those external factors; product instrument elements inside \(S\) span the Hermitian operator space there. The corresponding marginal therefore depends on an outside deterministic choice, so the cut is unsafe. For a total order, one witness to unsafety is the prefix immediately before a last active port that is output-active.
\end{proof}

For a nonempty family \(\mathcal F\) of supported nonidentity terms, call \(\mathcal F\) a \emph{blocking family} if
\begin{equation}
\bigcup_{t\in\mathcal F}P(t)
\subseteq
\bigcup_{t\in\mathcal F}Q(t).
\label{eq:blocking}
\end{equation}

\begin{theorem}[Finite-copy fixed-order criterion]
Let \(W\) be a valid process matrix on \(n\) declared ports. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item \(W\) is \(k\)-stable for every positive integer \(k\);
\item \(W\) is \(n\)-stable;
\item its supported nonidentity terms contain no blocking family;
\item \(W\) admits a fixed-compatible total order (equivalently, it admits a fixed-compatible partial order).
\end{enumerate}
If these conditions fail, the least failing copy number is the minimum cardinality of a blocking family and is at most \(n\).
\end{theorem}

\begin{proof}
In the orthogonal product basis on \(k\) separately labelled copies, a moment is the product of the corresponding single-copy moments. Regrouping the wire factors at each port does not change this coefficient. For a tuple \(t_1,\ldots,t_k\) of supported nonidentity terms, the grouped input-only and output-active sets are
\begin{equation}
P_{\rm grp}
=
\left(\bigcup_{r=1}^kP(t_r)\right)
\setminus
\left(\bigcup_{r=1}^kQ(t_r)\right),
\qquad
Q_{\rm grp}=\bigcup_{r=1}^kQ(t_r).
\label{eq:grouped-support}
\end{equation}
By the process normalization support rule, the grouped product is invalid exactly when this tuple is blocking. Identity strings may pad a shorter tuple, and repeating a term does not change either union. Thus the first failing copy number equals the minimum size of a blocking family.

It remains to bound that size. Given a blocking family \(\mathcal F\), let \(Q_*=\bigcup_{t\in\mathcal F}Q(t)\). This set is nonempty: each valid nonidentity term has a nonempty input-only set, and \eqref{eq:blocking} would be impossible if \(Q_*\) were empty. For each \(i\in Q_*\), select one term \(t_i\in\mathcal F\) with \(i\in Q(t_i)\). The selected subfamily still has output-active union \(Q_*\), while its input-only union is a subset of the original input-only union and hence of \(Q_*\). It is therefore blocking and has at most \(|Q_*|\leq n\) members. This proves that any failure occurs by the \(n\)-th power.

If a compatible total order exists, take the last port active in any nonempty family of terms. Every term active at that port has it as its last active port, so the port is input-only in every such term. The family cannot block.

Conversely, suppose there is no blocking family. For the family of all remaining supported terms, there is a port in
\[
\bigcup_tP(t)\setminus\bigcup_tQ(t).
\]
Place that port last among the unplaced ports and remove all terms active there. Every removed term is input-only at that port. The no-blocking property is inherited by the remaining terms, so the procedure iterates until all terms have been removed. Append any unused ports at the beginning. The resulting total order has the last-active-port property and is compatible by the safe-cut criterion. Finally, if a compatible partial order exists, any linear extension is compatible. \end{proof}

\section{A full-rank classical cycle attaining the copy bound}

Here \(n\ge2\), and we relabel the ports from zero. Let every port have a qubit input and a qubit output. Indices are taken modulo \(n\). Define
\[
T_i:=Z_{O_i}Z_{I_{i+1}},\qquad
W_\epsilon:=\frac{1}{2^n}
\left(\Id+\epsilon\sum_{i=0}^{n-1}T_i\right),
\qquad 0<\epsilon<\frac1n.
\]
Use the Pauli basis with the normalization of Section~3 for support tests, and unscaled Pauli words for the following contractions. The operators \(T_i\) act on disjoint input/output wires and commute. Their eigenvalues can be chosen independently, so the smallest eigenvalue of the bracket is \(1-n\epsilon>0\). Hence \(W_\epsilon\) is full rank and \(\Tr W_\epsilon=2^n=d_O\).

Each \(T_i\) is input-only at port \(i+1\) and output-active at port \(i\). The process is valid by the support rule. It is also a convex mixture of valid one-edge processes:
\[
W_i:=\frac{1}{2^n}\bigl(\Id+n\epsilon T_i\bigr),
\qquad
W_\epsilon=\frac1n\sum_{i=0}^{n-1}W_i.
\]
Each \(W_i\) is a noisy classical one-way channel process with a fixed order. Thus \(W_\epsilon\) is causally separable; it is not a causal-inequality violation.

A nonempty proper subset of the directed cycle edges is not blocking: following selected edges around the cycle eventually reaches a missing edge, leaving a port with an input-only factor not covered by an output-active factor. The full set of \(n\) edges is blocking. The first invalid grouped power is therefore exactly \(n\). This proves sharpness of the universal copy bound.

The obstruction is detected by explicit grouped classical measure-and-prepare maps. At grouped port \(i\), let
\[
M_i^{(s_i)}
=
\frac{1}{2^n}
\left(
\Id+s_i Z_{I_i^{(i-1)}}Z_{O_i^{(i)}}
\right),
\qquad s_i\in\{-1,+1\}.
\]
Each is a positive CPTP Choi operator. It reads an input bit from copy \(i-1\), prepares an output bit in copy \(i\), and ignores the remaining inputs while preparing the remaining outputs maximally mixed. Contracting \(W_\epsilon^{\otimes n}\) with these maps gives
\[
Z_+=1+\epsilon^n,\qquad Z_-=1-\epsilon^n,
\]
where the sign is flipped at one grouped port between the two choices. Thus
\[
\Delta_n(W_\epsilon)\geq\epsilon^n.
\]
At the \(n\)-copy level, only the \(n!\) ordered tuples containing every cycle edge exactly once can contribute to the normalization defect. After dividing each grouped Choi operator by its input dimension, the tensor product is a density matrix. The removed trace factors cancel the prefactor \(2^{-n^2}\), so each Pauli contraction has magnitude at most one, so
\begin{equation}
\epsilon^n\leq\Delta_n(W_\epsilon)\leq n!\epsilon^n.
\label{eq:cycle-defect}
\end{equation}

The grouped measure-and-prepare maps are valid operations in the mathematical interface model. Their physical availability is not derived from the process-matrix axioms or from independent repetition. The cycle proves sharpness conditional on JC; it does not establish that every physical implementation permits these cross-copy controls.

\section{Trace-norm stability and the optimal exponent}

Let \(\Cfix\) be the union, over all total orders \(\pi\), of normalized density matrices \(W'/d_O\) corresponding to valid process matrices \(W'\) compatible with \(\pi\). In fixed finite dimensions this is a finite union of compact sets. Define
\[
d_{\rm fix}(\rho):=
\min_{v\in\Cfix}\norm{\rho-v}_1.
\]
We use the full trace norm, not the trace distance with its conventional factor \(1/2\).

\begin{theorem}[Sharp stability bound]
With the basis normalization specified above,
\begin{equation}
d_{\rm fix}(\rho)
\leq
\min\left\{
2,\,
(\sqrt D+2D)\sqrt{D^2-1}\,
[\Delta_n(W)]^{1/n}
\right\}.
\label{eq:stability}
\end{equation}
For every fixed \(n\geq2\) and fixed qubit input/output dimensions, the exponent \(1/n\) is optimal in the worst case. No optimality claim is made for the dimension-dependent prefactor.
\end{theorem}

\begin{proof}
If \(\Delta_n(W)=0\), the finite-copy criterion gives a compatible total order and the distance is zero. If \(\Delta_n(W)\geq1\), the trivial trace-norm bound between density matrices gives \(d_{\rm fix}(\rho)\leq2\). Assume \(0<\Delta_n(W)<1\), and choose
\[
\Delta_n(W)^{1/n}<\tau\leq1.
\]
Retain only the supported nonidentity terms with \(|q_t|\geq\tau\). If these terms contained a blocking family, the finite-copy theorem would give a blocking subfamily of size \(k\leq n\). The signed deterministic-operation test used in the normalization lemma, applied to that tuple, yields
\[
\Delta_n(W)\geq\prod_{r=1}^k|q_{t_r}|
\geq\tau^k\geq\tau^n,
\]
contrary to \(\tau^n>\Delta_n(W)\). Thus the retained terms have no blocking family and admit a compatible total order \(\pi\).

Let \(P_\pi\) be the Hilbert--Schmidt orthogonal projection onto the span of the identity and all product basis terms satisfying the last-active-port rule for \(\pi\). Put
\[
E:=\rho-P_\pi\rho,\qquad h:=\norm{E}_\infty.
\]
The projection preserves trace. Every discarded coefficient has magnitude less than \(\tau\), and every product basis element has Hilbert--Schmidt norm at least one. Since the operator space has dimension \(D^2\),
\[
\norm{E}_2^2
=
\sum_{t\ {\rm discarded}}
\frac{|q_t|^2}{\norm{B_t}_2^2}
\leq(D^2-1)\tau^2.
\]
The projection need not preserve positivity. This is repaired by defining
\begin{equation}
v:=
\frac{P_\pi\rho+h\Id}{1+Dh}.
\label{eq:positive-repair}
\end{equation}
Since \(P_\pi\rho=\rho-E\) and \(E\leq h\Id\), the numerator in \eqref{eq:positive-repair} is positive. Its trace is \(1+Dh\), so \(v\) is a density matrix. The identity belongs to every fixed-order support subspace, and the other terms of \(P_\pi\rho\) satisfy the last-active-port rule. Hence \(v\in\Cfix\).

Finally,
\[
v-\rho
=
\frac{-E+h(\Id-D\rho)}{1+Dh}.
\]
Using \(\norm{E}_1\leq\sqrt D\,\norm{E}_2\), \(h\leq\norm{E}_2\), and
\[
\norm{\Id-D\rho}_1
\leq\norm{\Id}_1+D\norm{\rho}_1=2D,
\]
we obtain
\[
\norm{v-\rho}_1
\leq
(\sqrt D+2D)\norm{E}_2
\leq
(\sqrt D+2D)\sqrt{D^2-1}\,\tau.
\]
Taking \(\tau\downarrow\Delta_n(W)^{1/n}\), and combining with the trivial bound \(2\), proves \eqref{eq:stability}.
\end{proof}

\begin{proof}[Optimality of the exponent]
For the cycle family, every total order must orient at least one directed cycle edge backwards. Using the unscaled Pauli word, the corresponding moment \(\Tr(\rho_\epsilon T_i)=\epsilon\) is zero for every process compatible with that order. Since \(\norm{T_i}_\infty=1\), trace duality gives
\[
d_{\rm fix}(\rho_\epsilon)\geq\epsilon.
\]
Conversely, delete just the closing edge from the normalized cycle. The remaining path admits the order along the path, and the bracket has minimum eigenvalue \(1-(n-1)\epsilon>0\). The difference is \(\epsilon T_{n-1}/D\), whose trace norm is exactly \(\epsilon\) since the Pauli word is unitary. Thus \(d_{\rm fix}(\rho_\epsilon)=\epsilon\).
Combining this with \eqref{eq:cycle-defect},
\[
d_{\rm fix}(\rho_\epsilon)\geq\epsilon,\qquad
\Delta_n(W_\epsilon)\leq n!\epsilon^n.
\]
If a uniform bound \(d_{\rm fix}\leq C\Delta_n^b\) held with \(b>1/n\) at fixed \(n\) and fixed qubit dimensions, then
\[
\epsilon\leq C(n!)^b\epsilon^{nb}
\]
for all sufficiently small \(\epsilon>0\), which is impossible because \(nb>1\). Thus the exponent \(1/n\) is optimal in the stated worst-case sense. \end{proof}

\section{Operational interpretation and finite-precision tests}

The defect \(\Delta_n(W)\) is defined through hypothetical deterministic grouped controls. It is not an anomalous probability that can be observed in a valid physical experiment. The theorem instead says that if the single-trial process is assumed to repeat independently, while all the specified same-port grouped controls are also assumed to be physically available, then exact normalization of the grouped product forces fixed-order compatibility. A measured incompatibility rejects this conjunction of assumptions; it does not by itself identify which premise fails.

For any compatible total order, the last active port of a tuple is input-only in every constituent active there. Thus all compatible total orders persist under grouping. Conversely, padding with identities preserves each violating term. The same conclusion holds for partial orders since every downset is a prefix of some linear extension. For example, on three qubit ports a normalized state proportional to \(\Id+c(Z_{O_1}Z_{I_2}Z_{I_3}+Z_{I_3})\), with \(0<c<1/2\), is positive and valid. Compatibility requires either \(1\prec2\) or \(1\prec3\), yielding two distinct minimal orders.

The obstruction can be tested using classical measure-and-prepare operations. For a blocking tuple \(t_1,\ldots,t_k\), group its product basis string by port and write the local factor as \(A_i\otimes C_i\). At every active port \(C_i\) is traceless. The grouped maps
\[
M_i(s_i)=\frac{\Id+s_i A_i\otimes C_i}{d_{O_i}^{\,k}},
\qquad s_i\in\{-1,+1\},
\]
are CPTP. A signed average over all signs isolates the product moment:
\[
\frac{1}{2^m}
\sum_{s}
\left(\prod_{i\ {\rm active}}s_i\right)
\left(
\Tr\!\left[W^{\otimes k}\bigotimes_iM_i(s_i)\right]-1
\right)
=
\prod_{r=1}^k q_{t_r},
\]
where \(m\) is the number of active ports. Diagonalizing \(A_i\) implements the map by measuring its spectral projections (transposed in the Choi basis) and preparing \((\Id+s_i a C_i)/d_{O_i}^k\) for eigenvalue \(a\). These maps require classical joint routing of input information across copies to output preparation; no entangled measurement or coherent cross-copy gate is required, but the routing capability itself remains an assumption.

To estimate a moment, diagonalize each local input factor as \(A_i=\sum_a a P_a\) and output factor as \(C_i=\sum_b b Q_b\). Use instrument elements \(P_a\otimes Q_b/d_{O_i}\), which sum to the depolarizing Choi operator. Scoring the product of all local scores \(ab\) gives a variable in \([-1,1]\) with expectation \(q_t\). If \(m_0\) moments are estimated from \(L\) independent experimental blocks per setting, a union bound and Hoeffding's inequality for bounded variables in \([-1,1]\) give the simultaneous error radius
\[
\eta=\sqrt{\frac{2\log(2m_0/\alpha)}{L}}
\]
with confidence at least \(1-\alpha\). For a blocking family larger than the number of ports, first choose a blocking subfamily of size at most that number. A certified blocking family of size at most the number of ports for which every estimated moment satisfies \(|\widehat q_t|>\eta\) yields the finite-precision lower bound
\[
\Delta_n(W)\geq\prod_{t\in\mathcal F}(|\widehat q_t|-\eta).
\]
Independence across experimental blocks and calibration of the instruments are separate statistical premises; they are not consequences of IR. The result does not claim a dimension-free operational norm bound, an optimal prefactor, or an experimental implementation of every JC map.

\section{Restricted orders of access across copies}\label{sec:access}

A laboratory may store memory between visits without being able to rearrange them. For each \(k\), let \(\mathcal A_k\) be a set of rows. A row specifies one permutation of the \(k\) copy labels at each port. The laboratories must use a single row together. In the indicated order, a deterministic local comb satisfies
\[
 C_j\ge0,\qquad \Tr_{O(j)}C_j=\Id_{I(j)}\otimes C_{j-1},
 \quad 1\le j\le k,\qquad C_0=1,
\]
up to wire permutations. Allow every such comb independently at each port of the row. Write \(e_k\) for the defect in \cref{eq:defect} with this restriction, setting it to zero for an empty table. Assume that restricting a row to any nonempty common subset of labels and applying any one common bijection to consecutive labels gives an allowed row at that smaller size. In particular, simultaneous relabeling is allowed. This hypothesis does not require extension to larger rows.

\begin{theorem}[Finite tests and stability for restricted access]\label{thm:access}
For a given row, normalization fails for some combs exactly when there is a tuple of supported strings, not all identity, such that at every active port the last active slot in that port's order has a nonidentity output. If a tuple uses \(b\) active ports, failure is witnessed at some size at most \(b\).

Let \(\mathcal S_{\mathcal A}\) consist of normalized valid processes passing all rows at every size. With \(e=\max_{1\le k\le n}e_k\),
\[
 \min_{v\in\mathcal S_{\mathcal A}}\trnorm{\rho-v}
 \le \min\{2,(\sqrt D+2D)\sqrt{D^2-1}\,e^{1/n}\}.
\]
The exponent is sharp even for some families strictly restricting the available rows.
\end{theorem}

\begin{proof}
For any active local string, remove trailing identity slots by the comb recursion. If its last active slot has only a nonidentity input, the output trace produces an identity on that input, killing the contraction. In the absence of a witnessing tuple, only the global identity contributes, giving one.

Conversely, write \(X_i\) for the port factor of a witnessing tuple. On active ports use
\(C_k=(\Id+s_iX_i)/d_{O_i}^k\) with independent signs. Positivity follows from the operator norm bound. Each trailing identity slot reduces the denominator by one factor \(d_{O_i}\) under the output trace and leaves the required input identity. At the last active slot the perturbation disappears under the output trace. Earlier levels are depolarizing. Use depolarizing combs throughout inactive ports. As in Section~6, the signed average isolates exactly \(\prod_{j=1}^k q_{t_j}\), including factors \(q_0=1\). Consequently \(e_k\) dominates the absolute value of this product.

Retain the union of the last active labels, one from each active port. All these last slots survive with the same relative orders. No new port becomes active. The restricted row is allowed after common relabeling and its retained moments are nonzero. This proves the size bound without assuming monotonicity of \(e_k\).

The passing set is compact by continuity of the tests and contains the maximally mixed state. If \(e=0\) the reduction gives membership, and \(e\ge1\) is trivial. Otherwise retain the identity and precisely the nonzero moments with magnitude at least \(\tau\), where \(e^{1/n}<\tau\le1\). A witness using retained strings would shorten to \(m\le n\) such strings and imply \(e\ge\tau^m\ge\tau^n\). Write \(R\) for this truncation of \(\rho\), \(E=\rho-R\) and \(h=\norm{E}_\infty\). The state
\((R+h\Id)/(1+Dh)\) is positive and has no new nonidentity support. It remains single-trial valid by the support rule and passes every row. The error estimate in Section~5 applies since \(\HS{E}\le\sqrt{D^2-1}\tau\). Let \(\tau\) decrease to \(e^{1/n}\).

For sharpness, use the cycle of Section~4. At size \(n\) start the cyclic list at port \(i\) with label \(i-1\), followed by \(i\), using labels modulo \(n\). Take all common restrictions and relabelings of this row, with empty layers above \(n\). There are \(n!\) rows at size \(n\) instead of \((n!)^n\). The maps in Section~4 are allowed combs because the read precedes the write. Thus
\(\epsilon^n\le e\le n!\epsilon^n\), with no earlier failure. Any passing process must lose at least one of the \(n\) edge coefficients, since keeping all of them retains this witness. Applying trace duality to the corresponding unscaled Pauli word costs at least \(\epsilon\). Deleting the closing edge attains equality, since every fixed-order process passes every row. This proves sharpness. If nonempty layers are desired, add all synchronous rows at every size. They never detect a valid process, as shown below. For \(n=2\) this addition fills the size-two table.
\end{proof}

\paragraph{Strict separation for the same access family.}
With synchronized permutations the last nonidentity copy has an input-only port, so no witness exists. With all permutations, one can independently put an output-active slot last at each active port whenever a blocking tuple exists. Thus these two extremes give all valid processes and \(\Cfix\), respectively, as passing sets.

For three qubit ports let \(A,B\) share their permutation and let \(C\) choose freely at every size. This family satisfies the restriction hypothesis. Place the two-edge cycle on \(A,B\) and tensor with the one-port process \(\Id/2\) at \(C\). The synchronized argument applies to its only active ports at every size, although the cycle precludes a fixed order. Move the cycle to \(A,C\) with \(B\) idle. Opposite permutations at \(A,C\) detect it at size two. Thus the same intermediate family has a passing set strictly between the extremes. These are algebraic tests conditional on access, with no assertion of physical schedulability.

\section{Exact single-copy repair under local instruments}\label{sec:repair}

A support deletion can be optimal in the cycle calculation yet wasteful in another metric. For two parties with qubit input and output, define
\[
 d_{\rm loc}(W,V)=\tfrac12\sup_{M,N}
 \sum_{a,b}|\Tr[(W-V)(M_a\otimes N_b)]|.
\]
Here \(M,N\) are separate local instruments on a single copy, with no shared ancillary entanglement. The arguments are process matrices in the probability convention of Section~2. The target is the union of the two fixed orders. Neither the trace-norm estimate nor a comb defect is used in the optimization.

\begin{theorem}[Centering the residual spectrum]\label{thm:center}
Use input then output order locally. Let \(T=Z\otimes\Id\), and let \(H\) be Hermitian with zero output partial trace and extreme eigenvalues \(l<h\). Suppose each extreme eigenspace supports a density matrix \(P_-,P_+\), respectively, with output partial trace \(\Id/2\). Write \(L=H\otimes T\), \(R=T\otimes H\), and put
\[
 W=(\Id+c(L+R))/4,\qquad 0<c\le1/(2\norm H_\infty).
\]
The minimum local distance to either fixed order, and hence to their union, equals \(c(h-l)/4\). For order \(A\) before \(B\), an optimizer is
\[
 V_\alpha=(\Id+cL-\alpha c\,T\otimes\Id)/4,\qquad
 \alpha=-(h+l)/2.
\]
Direct deletion (\(\alpha=0\)) is optimal exactly when \(h=-l\).
\end{theorem}

\begin{proof}
The processes \((\Id+2cL)/4\) and \((\Id+2cR)/4\) are positive by the norm restriction, have trace four and obey the respective last-port rules. Their mean is \(W\), so its distance to the convex hull is zero. The input-only correction in \(V_\alpha\) preserves order and trace. For \(|\alpha|\le\norm H_\infty\), positivity follows from \(c(\norm H_\infty+|\alpha|)\le1\), which includes the center and zero.

The residual is \(cT\otimes(H+\alpha\Id)/4\). Each instrument has total trace two, so
\[
 d_{\rm loc}(W,V_\alpha)=
 \tfrac c2\max\{|l+\alpha|,|h+\alpha|\}.
\]
Indeed the right side is an upper bound by positivity of instrument elements. Alice's binary elements \((\Id\pm T)/4\) and Bob's one-outcome channel \(2P_\pm\) at the larger absolute endpoint attain it.

For an arbitrary process of order \(A\) before \(B\), take Alice's same binary instrument and Bob's two outcomes \(P_+,P_-\). The parity mean contracts with \(T/2\otimes(P_+-P_-)\). It vanishes on every candidate because the last party has identity output in each term and the difference has zero output trace. On \(W\) the mean is \(c(h-l)/2\), using \(\Tr T^2=4\) and \(\Tr TH=0\). Half the mean difference lower bounds total variation, matching the centered value. Interchange the parties for the reverse order.
\end{proof}

\paragraph{Two spectra.}
Write \(XY=X\otimes Y\) for Pauli products. For \(H=XX+YY+ZZ=2\,\mathrm{SWAP}-\Id\), the singlet projector and the symmetric projector divided by three meet the marginal condition at \(-3,1\). Deletion costs \(3c/2\), while \(\alpha=1\) costs \(c\).

For \(H=XX+\sqrt2\,ZX+\sqrt2\,ZZ\), direct multiplication gives \(H^2=5\Id-2\sqrt2\,YY\). The operator \(Y\otimes\Id\) anticommutes with \(H\), giving symmetric endpoints \(\pm\nu\), where \(\nu=\sqrt{5+2\sqrt2}\). In the maximally entangled local vector
\((\Id\otimes e^{-itY/2})(|00\rangle+|11\rangle)/\sqrt2\),
the expectation is \((1+\sqrt2)\cos t+\sqrt2\sin t\). Taking \(t=\arctan(\sqrt2/(1+\sqrt2))\) and \(t+\pi\) attains the two endpoints with the required marginals. Deletion therefore costs the optimum \(c\nu/2\). Neither example determines the optimum for general residuals or shared entangled tests.

\section{Relation to prior work and scope}

The Hilbert--Schmidt support rule used here is established process-matrix framework. Jia and Sakharwade give a necessary-and-sufficient criterion for the validity of a product of two multipartite processes \cite{JiaSakharwade2018}. The blocking-family formulation is its direct multi-copy support extension: for \(k\) copies, the grouped input-only set is the union of the individual input-only sets minus the union of the output-active sets. The finite cover argument then yields the \(n\)-copy horizon, and the last-port elimination identifies absence of a blocking family with existence of a fixed-compatible total order. The two-copy cycle mechanism is already present in the earlier product-obstruction literature; the arbitrary-\(n\) full-rank cycle and the sharp stability exponent are the quantitative extensions emphasized here.

Allard Guérin, Krumm, Budroni and Brukner prove a no-go theorem for a universal composition map satisfying validity, consistency with tensor products on definite-order processes, and convex linearity \cite{AllardGuerin2019}. That is a different question: we fix the tensor product from IR and classify its validity under JC, rather than proposing an alternative composition rule.

Costa, Barrett and Shrapnel prove a de Finetti theorem for exchangeable quantum causal processes under a specified process-extendibility condition \cite{CostaBarrettShrapnel2025}. Exchangeability and process extendibility are not the same assumptions as exact independent factorization plus arbitrary matched-port joint control. No new process de Finetti theorem is claimed here.

The deterministic-comb projection criterion of Hoffreumon and Oreshkov \cite[Theorem 1]{HO} applies to an individual row. Section~\ref{sec:access} uses explicit signed tests to pass from individual rows to a finite bound across sizes and a quantitative approximation theorem. Restricted operations also enter causal witnesses \cite{Branciard}. Section~\ref{sec:repair} measures distance to the union of orders even for processes inside their convex hull.

The fixed-order equivalence assumes exact IR and full JC. The restricted theorem uses IR and the declared rows of combs. The local distance requires only single-copy probabilities. A fixed-compatible total order is an operational compatibility statement, not necessarily actual microscopic precedence. It need not be unique; the process may admit several compatible total orders or partial orders. The classical cycle is causally separable and therefore does not demonstrate genuine causal nonseparability. The result does not derive spacetime, a clock, a metric, or a universal causal structure. It does not exclude the quantum switch or other indefinite-order processes under physical access models in which the matched-port joint controls are not available.

The literature comparison is targeted rather than exhaustive. The support rule and two-process obstruction are attributed to prior work; no claim of absolute originality is made. The principal candidate contribution is the trace-norm stability estimate with its sharp worst-case exponent, together with the arbitrary-\(n\) cycle construction. The prefactor is dimension-dependent and is not claimed optimal.

\section*{Declarations}
Funding: None. Conflicts of interest: None. Lin Tao is the sole author. OpenAI ChatGPT and Codex assisted with research, proof development and checking, drafting, editing, and verification code. The author is responsible for the manuscript. Data availability: No empirical data were used. The supplementary archive contains the finite regression code and expected output. These checks do not replace the analytical proofs.


\begin{thebibliography}{9}

\bibitem{OreshkovGiarmatzi2016}
O. Oreshkov and C. Giarmatzi,
\newblock Causal and causally separable processes,
\newblock \emph{New Journal of Physics} \textbf{18}, 093020 (2016).
\newblock \href{https://doi.org/10.1088/1367-2630/18/9/093020}{doi:10.1088/1367-2630/18/9/093020}.

\bibitem{JiaSakharwade2018}
D. Jia and N. Sakharwade,
\newblock Tensor products of process matrices with indefinite causal structure,
\newblock \emph{Physical Review A} \textbf{97}, 032110 (2018).
\newblock Preprint: arXiv:1706.05532, \emph{Process Products Need Qualification}, §§II--III.
\newblock \href{https://doi.org/10.1103/PhysRevA.97.032110}{doi:10.1103/PhysRevA.97.032110}.

\bibitem{AllardGuerin2019}
P. Allard Gu\'erin, M. Krumm, C. Budroni and \v{C}. Brukner,
\newblock Composition rules for quantum processes: a no-go theorem,
\newblock \emph{New Journal of Physics} \textbf{21}, 012001 (2019).
\newblock Preprint: arXiv:1806.10374.
\newblock \href{https://doi.org/10.1088/1367-2630/aafef7}{doi:10.1088/1367-2630/aafef7}.

\bibitem{CostaBarrettShrapnel2025}
F. Costa, J. Barrett and S. Shrapnel,
\newblock A de Finetti theorem for quantum causal structures,
\newblock \emph{Quantum} \textbf{9}, 1628 (2025).
\newblock Preprint: arXiv:2403.10316.
\newblock \href{https://doi.org/10.22331/q-2025-02-11-1628}{doi:10.22331/q-2025-02-11-1628}.

\bibitem{HO}
T. Hoffreumon and O. Oreshkov, The multi-round process matrix,
\href{https://arxiv.org/abs/2005.04204}{arXiv:2005.04204} (2020).

\bibitem{Branciard}
C. Branciard, Witnesses of causal nonseparability: an introduction and a few case studies,
\emph{Scientific Reports} \textbf{6}, 26018 (2016).
\href{https://arxiv.org/abs/1603.00043}{arXiv:1603.00043}.

\end{thebibliography}
\end{document}